\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={Fox and geese on four and six files}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\title{Fox and geese on four and six files}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 10, 2026}
\begin{document}
\maketitle
\begin{abstract}
Siegel conjectured value diagrams for Fox and Geese on four and six columns from experimental evidence. The questions appear as B9(6) and B9(7) in the Guy--Nowakowski problem list. On four columns, with the northern geese at the top edge and at least five ranks, every free fox square has value over except the staggered formation's unlabeled corner, worth the board height minus one. The three exceptions drawn in the level formation (one zero and two switches from over to zero) occur when at least one rank lies behind the geese and at least five ranks remain from the northern geese through the bottom. On six columns, if that depth is at least eight, the labeled free squares alternate by rank between zero and star, with opposite parities in the two formations, as conjectured. Total height alone does not imply either backfield pattern. Deleting pairs of empty ranks gives finite certificates for the comparison games.

This work has not yet been reviewed by experts. The proofs, computations, code and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}
Fox and Geese is played on the squares of one color of a checkerboard. On Left's turn one goose moves one square diagonally downward. On Right's turn the fox moves one square diagonally up or down. Every move requires an empty destination. There are no captures. A player unable to move loses, so the geese win by trapping the fox and the fox wins if the geese run out of moves first. A game's value describes how it compares with other games when played in sums (Section~\ref{sec:compare}). Berlekamp, Conway and Guy study these values in \emph{Winning Ways} \cite[Ch.~20]{winning}. Siegel credits Berlekamp's eight-file analysis in his Figure~15 \cite[p.~107]{siegel}.

\paragraph{Siegel's conjectures.} Citing ``overwhelming experimental evidence,'' Siegel writes \cite[Figures~16--17, pp.~108--109]{siegel}:
\begin{quote}
The diagrams of Figure 16 are valid on the $n\times4$ Fox and Geese board, for all $n\ge5$. Furthermore, the range of values that appear on the $n\times4$ board can be classified completely.

The diagrams of Figure 17 are valid on the $n\times6$ Fox and Geese board, for all $n\ge8$.
\end{quote}

\paragraph{The coordinate questions.} Guy and Nowakowski \cite[B9(6)--(7), pp.~477--478]{guy} and Nowakowski \cite[B9(6)--(7), p.~73]{now} record the following questions from Siegel's thesis \cite{thesis}:
\begin{quote}
(6) On an $n\times4$ board with $n\ge5$ and Geese at $(b,n)$ and $(c,n-1)$ do all Fox positions have value \emph{over}? With the Geese on $(b,n)$ and $(d,n)$ are only other values $0$ at $(c,n-1)$ and $\{\emph{over}\mid0\}$ at $(b,n-2)$ and $(d,n-2)$?

(7) On an $n\times6$ board with $n\ge8$ and Geese at $(b,n)$, $(d,n)$ and $(e,n-1)$ do the positions $(a,n-2k+1)$, $(c,n-2k+1)$, $(e,n-2k+1)$ all have value $0$, and those at $(b,n-2k)$, $(d,n-2k)$, $(f,n-2k)$ all have value $\ast$? And if the Geese are at $(b,n)$, $(d,n)$ and $(f,n)$ are the zeroes and $\ast$s interchanged?
\end{quote}

\paragraph{Coordinates and values.} Call the columns \emph{files}, labeled from $a$ to $d$ or $f$. Number the rows (\emph{ranks}) downward from the northernmost goose at rank 0. The backfield has $B$ ranks above rank 0, and the depth $D$ counts ranks from 0 through the bottom, inclusive. The total height is $n=B+D$. Both lists put the northern geese on rank $n$, a hard top edge ($B=0$, $D=n$), so their rank $n-r$ is our rank $r$. A free square is playable and unoccupied by a goose. Choose the coloring with $b0$ playable; vertical reflection treats the other coloring. In the staggered formations the geese occupy $b0,c1$ or $b0,d0,e1$; in the level formations they occupy $b0,d0$ or $b0,d0,f0$.

In $\{L\mid R\}$, Left can move to $L$ and Right to $R$. In \emph{over}, $E=\{0\mid E\}$, Left can move to zero and Right can pass by returning to $E$. Zero has no moves. In the switch $T=\{E\mid0\}$ Left can move to over and Right to zero. In \emph{star}, $\ast=\{0\mid0\}$, either can move to zero.

\subsection{Main results}
\textbf{B9(6), staggered.} Every square labeled in Figure~16 has value over, as conjectured. The literal answer to ``all Fox positions'' is no: the unlabeled corner $d0$ is worth $n-1$.

\textbf{B9(6), level.} At the hard edge every free fox square has value over, so the answer about the three exceptional values is no. For $D\ge5$, the printed exceptions occur exactly when $B\ge1$: $c1$ has value zero and $b2,d2$ have value $T$.

\textbf{B9(7).} Yes. Below rank 0 the staggered formation gives zero on odd ranks and star on even ranks. The level formation interchanges these values. The answer covers each free square named by a positive $k$ within the board.

For the wavy tops in Siegel's figures, the depth $D$ matters. The next theorems cover the labeled squares for every backfield once $D\ge5$ or $D\ge8$, respectively, with the four-file hard-edge corrections just given. If the bounds on $n$ are read as total-height bounds allowing a backfield, the diagrams can fail (see the shallow boards below). Siegel's separate conjecture about the complete range of four-file values remains open.

\begin{theorem}\label{thm}
Let $B\ge0$ and $D\ge5$. Part (i) gives the values for a fox on a free square strictly below rank 0.
\begin{center}
\begin{tabular}{llll}
\toprule
Goose squares & Fox square & $B=0$ & $B\ge1$\\
\midrule
$b0,c1$ & any & $E$ & $E$\\
$b0,d0$ & $c1$ & $E$ & $0$\\
$b0,d0$ & $b2$ or $d2$ & $E$ & $T$\\
$b0,d0$ & all others & $E$ & $E$\\
\bottomrule
\end{tabular}
\end{center}
(ii) At $B=0$ the staggered formation has one further free square, $d0$, of value $D-1$. This is the only assertion for a fox on or behind rank 0.
\end{theorem}

Figure~\ref{fig:four} shows where the backfield changes the level formation.
\begin{figure}[ht]
\centering\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{c|cccc@{\quad}c|cccc@{\quad}c|cccc}
\multicolumn{5}{c}{Staggered, $B=0$}&\multicolumn{5}{c}{Level, $B=0$}&\multicolumn{5}{c}{Level, $B\ge1$}\\
 & $a$ & $b$ & $c$ & $d$ & & $a$ & $b$ & $c$ & $d$ & & $a$ & $b$ & $c$ & $d$\\
\hline
0 & & G & & $D-1$ & 0 & & G & & G & 0 & & G & & G\\
1 & $E$ & & G & & 1 & $E$ & & $E$ & &1 & $E$ & & $0$ &\\
2 & & $E$ & & $E$ & 2 & & $E$ & & $E$ &2 & & $T$ & & $T$\\
3 & $E$ & & $E$ & & 3 & $E$ & & $E$ & &3 & $E$ & & $E$ &\\
\end{tabular}
\caption{Four files, $D\ge5$. G marks a goose. In the first two panels no ranks lie behind the geese ($B=0$). Every free lower square omitted from the three panels has value $E$.}\label{fig:four}
\end{figure}

\begin{theorem}\label{six}
Let $B\ge0$ and $D\ge8$. For a fox on a free square of rank $r>0$, the values in the two six-file formations are
\[
\begin{array}{c|cc}
\text{goose squares}&r\ \text{odd}&r\ \text{even}\\ \hline
 b0,d0,e1 &0&\ast\\
 b0,d0,f0 &\ast&0 .
\end{array}
\]
\end{theorem}
This proves the interchange asked for in both listings of B9(7) \cite[B9(7)]{guy}\cite[p.~73, B9(7)]{now}. Figure~17 leaves the staggered fox square $f0$ unlabeled, and Theorem~\ref{six} gives no value there.

\paragraph{Shallow boards.} Total height alone is insufficient when $B\ge1$. On four files with $B=1,D=4$ (height 5), a staggered fox on $a3$ equals none of $0,E,T$. On six files with $B=1,D=7$ (height 8), a staggered fox on $a5$ differs from zero, and one on $b6,d6$ or $f6$ differs from star. At the same total height with $B=2,D=6$, a level fox on $f2$ or $f4$ differs from zero. Section~\ref{data} gives a direct replay of these comparisons.

\section{Comparing positions}\label{sec:compare}
In a disjunctive sum each turn consists of a move in one component. Negating a game exchanges the players and their options, so in $G-H$ one can play either on the board $G$ or in the auxiliary game $-H$. A \emph{stopper} admits no infinite play with the players moving in turn from any follower (a position reachable by play). Every board here is a stopper because each goose move decreases the total distance the geese can still advance. The games $0,E,T,\ast$ and the integers are also stoppers. Conway's comparison theorem \cite[Theorem~1, p.~97]{siegel} gives $G\ge H$ exactly when Left, moving second in $G-H$, can survive by winning or playing forever. By negation, $G\le H$ exactly when Right can survive moving second in that same difference. Equality therefore requires two strategies.

For the four-file table, $-H$ is zero, $-E$ or $-T$. In $-E$ Left may pass and Right may move to zero. In $-T$ Left may move to zero and Right to $-E$.

\section{Deleting pairs of ranks}
Mark both end ranks and the rank of each piece. The \emph{shortened description} is the board obtained by replacing every gap $g$ between consecutive distinct marks with a gap of length
\[
 q(g)=\min\{g,4+(g\bmod 2)\}.
\]
Keep each piece on its original file at its corresponding mark. For instance, gaps $4,6,8$ all shorten to 4, while 5 and 7 shorten to 5. Because only even numbers of ranks are removed, each retained rank has the same playable files. The geese are interchangeable.

\begin{lemma}\label{cut}
(i) Every four-file position $P$ has a representative $P'$ of height at most 29 with the same shortened description. (ii) The single moves of $P$ and $P'$ correspond bijectively, preserving the moving piece, direction and shortened description of the resulting position.
\end{lemma}
\begin{proof}
Take consecutive marks $i<j$ with $j-i\ge8$. Delete ranks $i+3,i+4$ and translate all lower ranks up by two. No piece or adjacent square is deleted, so each legal direction is legal after deletion and conversely: vacancy, boundaries and color agree at every destination. After any one move, the upper marks are at most $i+1$ and the lower marks at least $j-1$. A gap crossing the cut thus drops from $g\ge6$ to $g-2$, with $q(g)=q(g-2)$. Other gaps stay the same. Taking the distinct marks \emph{after} the move includes ranks gained, vacated or shared. The same calculation applies before the move. Repeat on the source board until every gap is at most seven. There are at most five distinct marks, so the height is at most $1+4\cdot7=29$.
\end{proof}

These deletions preserve the starting conditions in Theorem~\ref{thm}. A shortened gap below rank 0 still spans at least six steps, preserving $D\ge5$. A gap behind the geese stays positive, preserving whether $B=0$. The fox keeps its file and its order relative to the goose ranks. Its rank may change by an even number, preserving color; no cut can create or destroy a one- or two-rank offset because the shortened gap still exceeds two.

\section{Proof of Theorem~\ref{thm}}
The certificate marks tuples consisting of a shortened board, an auxiliary game, a designated survivor and a side to move. Call the marks \emph{closed} if they obey two rules. On the survivor's turn at least one move must lead to another marked tuple. On the opponent's turn every move must do so. Both rules include moves in the auxiliary game. A survivor without a move fails the first rule, whereas an opponent without a move has already lost.

Section~\ref{data} checks closure and both second-player marks (the starting tuples in which the designated survivor moves second) for the table on boards through height 29. Lemma~\ref{cut} transfers this check to any height. At each turn the survivor takes a witness on the representative of the current physical position and makes its corresponding move. Conversely, every physical reply corresponds to one covered by the opponent rule. The resulting child has the required mark in either case, so the strategies continue against every reply. The comparison theorem gives each equality.

For the remaining corner call the goose on $c1$ the guard and the one on $b0$ the runner. In the difference with $D-1$, Right has $D-1$ optional moves in the negative integer, called passes. With Left second, keep the guard on $c1$ and send the runner along $b0,a1,b2,a3,\ldots$ to the last rank. The fox cannot move on the board, so Right loses after using all $D-1$ passes.

With Right second, pass after each runner advance while the guard stays on $c1$. At most $D-1$ passes are needed. When the guard moves, take $c1$. If $b0$ is vacant, no goose can ever reach $c1$, and the fox can shuttle between $c1$ and $d0$. If $b0$ is still occupied, the guard has just reached rank 2 and all passes remain. Stay on $c1$ by passing after each further guard move, of which there are at most $D-3$. When the runner moves it cannot enter the occupied $c1$, and the shuttle is safe. If Left runs out of moves sooner, Right already wins. Right thus survives, establishing the other comparison. \hfill$\square$

\section{Proof of Theorem~\ref{six}}
The board, zero and star are stoppers, so Conway's theorem again reduces equality to the two second-player survival tests in $G-H$. Here $-H=H$. Either player can consume the star by moving to zero. It can be used only once, so Left's remaining turns advance geese and survival in this difference means winning.

Mark the ends and the ranks of the four pieces, retaining each gap $g$ as $\min\{g,6+(g\bmod2)\}$. For consecutive marks $i<j$ at distance at least ten, delete ranks $i+3,i+4$ as in Lemma~\ref{cut}. Every single move still has a legal counterpart. Every gap crossing the cut after a move was at least $j-i-2\ge8$, so it has the same shortened value after deletion. This holds before the move as well. A cut below rank 0 leaves at least eight steps in that gap. Thus $D\ge8$ persists, as do the formation, the order and parity of ranks, and the files. The six marks give at most five gaps. On repeating the deletion the representative has height at most $1+5\cdot9=46$, and its shortened description has height at most $1+5\cdot7=36$.

The checks in Section~\ref{data} establish closure on those representatives and both second-player marks for each required start. At every turn the move correspondence supplies the survivor's legal witness and covers every opponent reply, as in the four-file proof. This proves the two equalities in each row. \hfill$\square$

\section{Computational verification and data availability}\label{data}
On four files, 23,760 shortened boards carry twelve-bit masks. The two second-player marks are required at each of 630 distinct starting comparisons. A Python checker enumerates physical boards through height 29 and computes adjacency before shortening each child. An independent C++ checker enumerates consecutive gaps and legal directions.

On six files, 8,155,344 of 8,155,392 shortened boards carry positive assertions. One checker enumerates physical placements with all gaps at most nine. A second independently expands each gap of six or seven in a shortened description by zero or two steps. These are all representatives up to the gap bound. Both check closure on 26,297,880 representatives of positive boards and require both marks at each start (1,880 distinct comparisons). Only positive assertions need justification in either certificate.

The \href{https://github.com/6/clank-lab/tree/four-file-fox-geese-v1/results/four-file-fox-geese}{companion distribution} contains the certificates in \texttt{data/} and the four checkers in \texttt{checks/}. From its root run \texttt{sh checks/run.sh} with Python~3, a C++17 compiler and xz. Allow about a minute, 200\,MiB memory and 400\,MiB of temporary disk. Each decoded row gives height, sorted goose squares, fox square and mask. Bit $4c+2s+t$ records safety for auxiliary component $c$, survivor $s$ and mover $t$. Left is 0 and Right is 1. The six-file masks are run-length encoded and xz-compressed. The distributed file names and SHA-256 digests are
\begin{flushleft}\footnotesize\ttfamily
invariant.txt\\
ca0c86036faebbc98280471a255259ccb2f5cb20ee67cae5a483eff1143581ad\\
six-masks.txt.xz\\
d5437e9b373b5389ec95136eac4c0d10f24eb06383be6e64b45ce428f479677a
\end{flushleft}
The same command also runs \texttt{checks/thresholds.py} for the shallow boards. It builds the reachable comparison game directly, without shortening any board. Starting from a survivor unable to move, it propagates forced losses backward through every survivor move or a single opponent reply. The unmarked states admit survival by the two closure rules above.

\end{document}